\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[a4paper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs,tabularx,graphicx}
\usepackage{microtype,needspace,url,csquotes,float}
\usepackage{caption}
\usepackage{placeins}
\usepackage[backend=biber,style=apa,sorting=nyt]{biblatex}
\AtBeginBibliography{\small\sloppy}
\let\citep\parencite
\let\citet\textcite
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={Exact Counting and Enumeration of Rubik's Cube Configurations under Partial Observation: Application to Multi-Sided Mosaics},pdfauthor={Andrey Maslov},pdfsubject={Exact counting and enumeration of Rubik's Cube configurations under partial observation and multi-sided mosaic applications},pdfkeywords={Rubik's Cube, partial observation, enumeration, multi-sided mosaics, dual-sided mosaics, four-sided belt mosaics},pdfcreator={LaTeX}}

\newtheorem{definition}{Definition}
\newtheorem{proposition}{Proposition}
\newtheorem{lemma}{Lemma}
\newtheorem{theorem}{Theorem}
\newtheorem{problem}{Problem}

\title{Exact Counting and Enumeration of Rubik's Cube Configurations under Partial Observation: Application to Multi-Sided Mosaics}
\author{Andrey Maslov\\
Faculty of Computer Science, HSE University\\
\texttt{anddmimaslov@edu.hse.ru}}
\date{November 2026\\[3pt]\small DOI: \href{https://doi.org/10.5281/zenodo.24568697}{10.5281/zenodo.24568697}}

\begin{document}
\maketitle

\begin{abstract}
This paper develops an exact mathematical and computational framework for counting and enumerating physically reachable Rubik's Cube configurations under partial sticker observation. The core component, \textit{CubeState}, counts all reachable configurations consistent with arbitrary partial sticker constraints and enumerates compatible configurations on demand. Its exact counting method employs dynamic programming over corner and edge assignments, together with the cube's orientation and permutation-parity invariants. Correctness is established mathematically and supported by independent validation procedures.

As an application of this framework, we investigate the construction of multi-sided Rubik's Cube mosaics, in which image blocks are represented by prescribed colour patterns on different faces of the same physical cube. We developed the \textit{dsCubeMosaic} system for creating dual-sided mosaics (two prescribed \(3\times3\) colour blocks on distinct faces, either adjacent or opposite). The system prepares images, assigns working faces and centres, adapts incompatible dual-sided colour blocks using the exact counting and reachability methods, and generates assembly instructions. The four-sided extension, implemented in \textit{MultiSidedCubeMosaic}, uses a cost-based dynamic programming method to find a reachable completion for a selected cube orientation while minimising non-centre sticker changes, with palette distance as a tie-breaker.

Together, these mathematical and algorithmic methods enable the creation of multi-sided mosaics by adapting source images to cube-colour constraints, identifying physically reachable cube configurations, and generating the corresponding assembly algorithms.
\end{abstract}


\section{Introduction}
\label{sec:introduction}

The Rubik's Cube is a classical example of a finite combinatorial state space, with approximately $4.3\times10^{19}$ physically reachable configurations. Its group structure, search algorithms, and computational complexity are well studied \citep{joyner1997,kociemba1992,rokicki2014,rokicki_cube20}. We ask how many complete reachable states remain compatible when only some sticker colours are prescribed. The resulting algorithm counts these states and can enumerate them on demand.

Beyond the puzzle, each $3\times3$ face has been used as a matrix of coloured pixels in Rubik's Cube mosaics. The artistic practice known as \emph{Rubikcubism} developed through Invader's work in the mid-2000s, using the cube's six-colour palette and the visual effect of images becoming clearer at a distance \citep{invader2025rubikcubist}. Cube Works Studio subsequently developed large-scale artworks using the same physical medium \citep{cubeworks2016macau}. The study arose from designing mosaics with different images on two faces of each cube. Image preparation creates a design in the cube's colour palette; combinatorial analysis determines whether the paired blocks are physically compatible.

Partial observations also arise in robotics and visual reasoning. A robot manipulating a cube may see only one or two faces \citep{christensen2006,aufranc2011,openai2019,wang2025cuberobot}. A human observer can inspect opposite faces of a cube from different viewpoints, or two adjacent faces from a single viewpoint. From any one external viewpoint, without moving the observer or the cube, no more than three of the six faces can be visible simultaneously; at least three faces remain out of sight. Figure~\ref{fig:partial-observation-variants} illustrates one-, two-, and three-face observations. The same partial-state question arises when vision-based systems infer cube configurations from incomplete images \citep{agostinelli2018,agostinelli2019,gao2025cubebench}. Estimating an unseen state differs from counting all reachable states consistent with the observed facelets. To our knowledge, this general sticker-level counting and enumeration problem has not previously been treated for arbitrary partial observations.

In this article, \emph{multi-sided mosaics} is an umbrella term for the dual-sided and four-sided classes defined above. A four-sided belt is a wrap-around composition: its four image surfaces are viewed by changing the viewing direction, rather than as four faces simultaneously visible from one fixed viewpoint.

\begin{figure}[H]
\centering
\includegraphics[width=\linewidth]{figures/fig01.jpg}
\caption{Examples of partial visual observations of a $3\times3\times3$ Rubik's Cube: one visible face (left), two adjacent visible faces (centre), and three visible faces (right). From one fixed external viewpoint, no more than three faces are visible at once.}
\label{fig:partial-observation-variants}
\end{figure}

Formally, an observation assigns colours to an arbitrary subset of the 54 facelets of a \(3\times3\times3\) cube. We compute the number of reachable full configurations consistent with those assignments and, when required, enumerate them. This mathematical procedure is an \textbf{exact reachability oracle for partial observations}. Its software implementation, \textit{CubeState}, computes the number of compatible reachable states and generates explicit completions on demand.

For an arbitrary partial observation, no simple closed product formula analogous to the order of the full cube group follows from the standard group decomposition, because the observation may constrain any subset of stickers in any colour combination. Nevertheless, the cube's algebraic structure makes the problem computationally tractable. Each sticker belongs to exactly one movable physical element: one of eight corner pieces or one of twelve edge pieces. Centre pieces are fixed and define the coordinate frame. Therefore the constraints induced by a partial observation factor into independent corner and edge subproblems. These subproblems are coupled only by the well-known parity invariant: the permutation parity of the corners must equal the permutation parity of the edges \citep{joyner1997,kociemba1992}. We exploit this factorization and solve each side by dynamic programming over subset masks, orientation sums, and permutation parity. For the \(3\times3\times3\) cube, the resulting tables contain only \(1{,}536\) corner states and \(16{,}384\) edge states, replacing exhaustive search over \(4.3\times10^{19}\) configurations.

We prove correctness of the counting recurrence and validate the implementation with analytical boundary cases, computed reference counts, independent Kociemba-based reachability checks \citep{kociemba1992}, and count--enumeration consistency tests. These reference values also provide regression targets for other implementations.

For the mosaic application, we developed \textit{dsCubeMosaic}, which uses \textit{CubeState} to construct dual-sided mosaics (two images on distinct faces of each cube, either adjacent or opposite). It verifies the compatibility of the paired colour blocks, applies heuristic repairs where necessary, and generates assembly instructions. Four configurations, combining the two face topologies with fixed or free centre assignment, were tested on a total of 400 cube positions; a control mosaic was physically assembled. A later extension, \textit{MultiSidedCubeMosaic}, adds four-sided (belt) mosaics (four image blocks on the four lateral faces in each cube's selected orientation). A \(10\times10\) example is reported in Section~\ref{subsec:four-sided}. Earlier symmetric MDSI and CDSI constructions are reviewed in Section~\ref{sec:related}.

The contributions of the paper can be summarized as follows.

\begin{enumerate}
\item \textbf{Problem formalization.}
We formalize the problem of exact counting and enumeration of reachable Rubik's Cube configurations compatible with an arbitrary partial sticker observation.

\item \textbf{Exact dynamic-programming oracle.}
We derive an efficient oracle based on factorization into independent corner and edge subproblems and aggregation through the permutation-parity invariant. For the \(3\times3\times3\) cube, the counting step uses two fixed-size dynamic-programming tables; a separate enumerator constructs explicit compatible states on demand.

\item \textbf{Validation and reference values.}
We validate the oracle on analytic special cases, independent solver verification, and count--enumeration consistency, and provide reference counts for reference observations.

\item \textbf{Application to multi-sided mosaics.}
We apply the oracle to feasibility checking and automated assembly of dual-sided mosaics for arbitrary image pairs, using both adjacent and opposite face topologies, and report a four-sided belt extension with four prescribed faces per cube.
\end{enumerate}

Section~\ref{sec:related} reviews related work; Sections~\ref{sec:problem}--\ref{sec:validation} present the model, algorithm, proofs, and validation; and Sections~\ref{sec:application}--\ref{sec:conclusion} describe the mosaic application, limitations, and conclusions.

\section{Related Work}
\label{sec:related}

Relevant work spans cube solving and group enumeration, learning from partial observations, and Rubik's Cube mosaics.

\subsection{Exact solving, search, and diameter}

The Rubik's Cube has long served as a benchmark for combinatorial search, including early computer-based simulations discussed by Hofstadter \citep{hofstadter1981}. Thistlethwaite proposed a multi-stage solving method based on nested subgroups and gave one of the first rigorous upper bounds on solution length, 52 moves in the half-turn metric \citep{thistlethwaite1981}. Kociemba's two-phase algorithm became a practical standard for solving arbitrary fully specified cube states by first moving the cube into an intermediate subgroup and then solving within that subgroup \citep{kociemba1992}. Korf introduced pattern databases for optimal search with IDA*, storing exact distance estimates for simplified projections of the full state \citep{korf1997}. Subsequent work improved upper bounds on the diameter of the cube graph \citep{kunkle2007}, culminating in the proof by Rokicki, Kociemba, Davidson, and Dethridge that God's number is twenty in the half-turn metric \citep{rokicki2014,rokicki_cube20}.

These results answer path-finding or distance-estimation questions under the assumption that the complete state is known. A solver receives a fully observed scrambled state and returns a sequence of moves to the solved state. Pattern databases do operate on partial projections of the state, but their purpose is to estimate distances for search heuristics, not to count or enumerate all full reachable states compatible with an arbitrary sticker observation. Thus, classical exact solving, distance estimation, and diameter computation address computational problems different from the one studied here.

\subsection{Algebraic enumeration of the cube group}

The physically reachable cube positions form the orbit of the solved colouring under the quarter-turn group. Each generator is a permutation of the 54 labelled facelet positions, and the resulting action induces coupled permutations and orientations of the eight corners and twelve edges. The classical group-order formula incorporates the two orientation-sum constraints and equality of corner and edge permutation parities \citep{joyner1997,kociemba1992}. In Section~\ref{sec:problem} we specify all six generating facelet permutations explicitly in the index convention used by the oracle. This makes the correspondence between the algebraic group action and the sticker-level counting problem reproducible, rather than leaving it at an abstract group description.

Exact counting of restricted permutations with prescribed parity has also been studied independently of the Rubik's Cube. \citet{baltic2016} investigate the enumeration of even and odd permutations under restrictions on admissible positions, using combinatorial recurrences and connections with permanents. Their results concern restricted permutations without the piece-orientation constraints of the Rubik's Cube. In contrast, the present problem involves admissible piece--orientation assignments induced by arbitrary sticker observations, modular orientation-sum constraints, and the coupling of corner and edge permutation parities. The contribution claimed here is not the general idea of parity-separated permutation counting or subset-based dynamic programming, but their integration into an exact counting and enumeration procedure for reachable Rubik's Cube configurations under arbitrary partial sticker observations.

A related programming challenge posed by Allan in 2026 asks for the number
of reachable completions of the visible stickers on three mutually adjacent
faces of an already solvable cube \citep{allan2026halfcube}. This fixed
three-face observation is a special case of the arbitrary sticker-level
observation model studied here. Unlike the challenge, our formulation also
handles infeasible observations and provides a general dynamic-programming
counting procedure with a correctness proof.

\subsection{Machine learning, robotics, and partial observability}

From the late 2010s onward, the Rubik's Cube became a testbed for deep learning and embodied AI. Agostinelli, McAleer, Shmakov, and Baldi showed that a cube can be solved by neural methods without human-designed heuristics, using Autodidactic Iteration and DeepCubeA \citep{agostinelli2018,agostinelli2019}. More recently, the CayleyPy project formulated cube solving as search and learning on Cayley graphs of permutation groups, with diffusion-based distance estimators that achieve high optimality on the \(3\times3\times3\) cube and extend to larger puzzles such as the \(4\times4\times4\) and \(5\times5\times5\) cubes \citep{chervov2025beats,chervov2025rl}. Generative flow networks have also been studied as a probabilistic framework for shortest-path sampling in discrete environments \citep{morozov2025gfn}, and related methods have been applied to more complex puzzles such as the Megaminx \citep{botz2026}.

In parallel, robotic systems have physically solved the cube. Early platforms such as RuBot II and CubeStormer separated perception, planning, and execution into distinct modules \citep{christensen2006,aufranc2011}. Later hybrid systems, including OpenAI's Dactyl, used learned low-level control while leaving high-level move planning to classical cube solvers \citep{openai2019}. Vision-language robotic systems have also been explored \citep{wang2025cuberobot}. These systems reflect a broader trend in embodied AI: neural methods are strong for perception and control, but symbolic planning still requires exact algorithmic modules.

The connection to partial observability becomes explicit in recent benchmarks such as CubeBench, which evaluates multimodal language models on interactive, long-horizon spatial reasoning under partial observations \citep{gao2025cubebench}. CubeBench shows that modern models struggle to reconstruct hidden parts of the cube state and to plan reliably without external algorithmic support. Formally, such settings are often described using partially observable Markov decision processes \citep{spaan2012}. However, most existing learning-based approaches either assume full observability or attempt probabilistic prediction of hidden state. They do not provide an exact procedure for counting and enumerating all reachable configurations compatible with an arbitrary partial sticker observation. The oracle developed in this paper supplies precisely such an exact module.

\subsection{Cube mosaics and dual-sided pattern classes}

Cube mosaics use the Rubik's Cube as a physical pixel matrix. In a one-sided mosaic, each cube contributes a visible \(3\times3\) block of colours, and the remaining five faces are irrelevant to the final image. In this setting, only one face is observed, so the feasibility constraints are substantially weaker than in the dual-sided case; the unobserved faces leave freedom to satisfy the remaining piece-placement, orientation, and parity constraints. Dedicated tools for one-sided mosaic design include Brian Kobasa's \href{https://thecubeabides.com/}{The Cube Abides}, Roman Strakhov's \href{https://bestsiteever.net/mosaic/}{Bestsiteever Mosaic} \citep{strakhov2020mosaic}, and Adler Weber's \textit{Tessellate} \citep{tessellateGitHub}. These tools address image discretization, palette reduction, and one-sided construction; the physical compatibility of two independently prescribed faces introduces a separate combinatorial constraint. Figure~\ref{fig:flower-mosaic} shows an author-made one-sided example.

\begin{figure}[!htbp]
\centering
\includegraphics[width=0.66\linewidth]{figures/fig02.jpg}
\caption{\emph{Flower} (2023), an original one-sided Rubik's Cube mosaic by the author, made from 400 Rubik's Cubes arranged in a $20\times20$ grid.}
\label{fig:flower-mosaic}
\end{figure}

For a dual-sided mosaic, two \(3\times3\) colour blocks prescribe 18 facelets on a single cube. The 36 unobserved facelets must complete a reachable state, subject to the cube's piece, orientation, and parity constraints. Some pairs of image blocks are therefore incompatible without adaptation.

Documented dual-sided cube mosaics include works in Oliver Wolff's \href{https://www.amazing-cube-art.com/}{portfolio}, the 1,908-cube installation by G\'abor Szab\'o and Mil\'an Baticz for the 2017 World Aquatics Championships in Budapest (\href{https://www.youtube.com/watch?v=f0v5f2Kr4dg}{installation video}), and the 4,500-cube mosaic assembled by a team led by Prithveesh K. Bhat at SDM Institute of Technology in 2016 \citep{mangalore2017certificate}.

Wolff used cubes with a modified colour palette \citep{donner2023wolff}; the Budapest installation also used a modified palette \citep{baticz2017hungarian,maslov2025mdsiBlog}. Its designers used a cost function and penalties to evaluate tens of millions of candidate image pairs \citep{baticz2017hungarian}. Bhat's mosaic used simplified, high-contrast outlines, reducing the visual detail that had to be represented on the two faces \citep{maslov2025mdsiBlog}.

Our work on structured dual-sided mosaics began with symmetrical patterns on opposite sides. The original concept was inspired by reversible Jacquard fabrics, whose reverse-side weave can form a colour-inverted version of the front pattern. We developed the first comprehensive system for two-colour Mirror Dual-Sided Inverse (MDSI) patterns, presented in the Rubik's guide \citep{maslov2021guide}. In 2021, we created the \emph{Sheddok mosaic}: a dual-sided textile-inspired pattern assembled from 4,800 Rubik's Cubes suspended on tensioned threads \citep{guinness2021sheddok}. In 2023, a second edition prepared with Tomas Rokicki presented optimised formulas for assembling these patterns \citep{maslovRokicki2023guide}. The formulas were also implemented in a \href{https://t.me/RubiksMosaic_bot}{Telegram Mosaic bot}.

The subsequent MDSI method formalised mirror images in inverse colours on opposite faces and developed a layer-by-layer approach for broader symmetrical patterns \citep{maslov2025mdsi}. Further, we extended the symmetrical approach: the CDSI (Corner Dual-Sided Isomorphic) class now incorporates adjacent faces via two-colour geometrically isomorphic patterns with opposite colour pairs \citep{maslov2026cdsi}. Both MDSI and CDSI methods allowed us to create patterns using a limited number of algorithms (258 for MDSI and 256 for CDSI) \citep{maslov2025mdsi,maslov2026cdsi}. These classes are algorithmically tractable because their symmetries restrict the space of permitted patterns. Figure~\ref{fig:mdsi-cdsi} shows examples of the two classes. Experimental MDSI tools are available as an \href{https://mdsi-solver.onrender.com/}{online solver} and a \href{https://mdsi-mosaic.onrender.com/}{mosaic builder}.

\begin{figure}[H]
\centering
\includegraphics[width=\linewidth]{figures/fig03.pdf}
\caption{MDSI mosaic on opposite faces and CDSI mosaic on adjacent faces from the author's previous work \citep{maslov2025mdsi,maslov2026cdsi}.}
\label{fig:mdsi-cdsi}
\end{figure}

A large-scale example appeared in 2024, when Mr.~Brainwash (Thierry Guetta) unveiled a dual-sided Rubik's Cube mosaic in collaboration with Rubik's. The project used nearly 10,000 cubes and was recognised by Guinness World Records as the largest dual-sided rotating puzzle cube mosaic (image), measuring 29.77~m\textsuperscript{2} \citep{mrbrainwash2024rubiks,guinness2024dualImage}. The author has described the project as drawing on the mirror-inverse concept underlying MDSI. According to that account, Roman Strakhov generated assembly sequences for the mosaic using breadth-first search (BFS); the search ran for several months and produced optimal solutions for approximately 90\% of the required patterns. The remaining cases were completed manually after extending the search by one further move was estimated to require about twenty times the computation already performed \citep{maslov2025mdsiBlog}.

A software implementation for dual-sided patterns using the classic palette of the Rubik's Cube, \textit{TwoSidedRubiksCubeMosaic}, was developed by Diego Zamalloa-Chion and Vinny Pagano \citep{zamalloaPaganoTwoSided}. It generates mosaics on opposite cube faces using colour selection, backtracking over candidate cube configurations, solvability checks, and Kociemba-based move generation. The search can become combinatorially expensive, so the program limits the time spent seeking a compatible configuration.

The dual-sided system proposed in this article accommodates arbitrary pairs of image blocks on two faces of the Rubik's Cube, extending the MDSI and CDSI methods. It includes both full-colour opposite-face and adjacent-face mosaics from two independent images. To our knowledge, the use of arbitrary full-colour image pairs on adjacent faces had not previously been addressed in the literature. We provide a mathematical and algorithmic foundation for these constructions based on the partial-observation problem. The application has also been extended to four-sided (belt) mosaics, in which four independent image blocks occupy the four lateral faces of each cube; an example is reported in Section~\ref{subsec:four-sided}.

Related mathematical-art studies also treat structural constraints as part of image making. \citet{calvete2026tetris} use integer optimisation to produce mosaics from Tetris tiles, while \citet{goldstine2022knitting} count admissible mosaic-knitting patterns and analyse their symmetries. Here, the constraints instead arise from the physically reachable states of a three-dimensional puzzle.

\section{Problem Formulation}
\label{sec:problem}

This section fixes the algebraic model of the cube, defines partial observations and the set of reachable configurations compatible with them, and states the two computational problems solved in the paper. The structural invariants introduced here are the ones exploited by the oracle in Section~\ref{sec:oracle}.

\subsection{Facelets, colours, and the cube group}

Let $\mathcal F:=\{0,1,\ldots,53\}$ index the facelet positions, in the face order $U$ (Up), $R$ (Right), $F$ (Front), $D$ (Down), $L$ (Left), and $B$ (Back), with each face read row by row from its upper left corner when viewed from outside the cube. The top edge of $U$ borders $B$, the top edge of $D$ borders $F$, and the left edges of $R$, $L$, and $B$ border $F$, $B$, and $R$, respectively. Thus the six faces occupy $0$--$8$, $9$--$17$, $18$--$26$, $27$--$35$, $36$--$44$, and $45$--$53$, and their central positions are
\[
\mathcal F_{\mathrm{ctr}}:=\{4,13,22,31,40,49\}.
\]
Let $C:=\{W,Y,R,O,G,B\}$ denote the six colours: $W$ (white), $Y$ (yellow), $R$ (red), $O$ (orange), $G$ (green), and $B$ (blue). The solved colouring $s_0:\mathcal F\to C$ is fixed by
\[
U=W,\qquad R=R,\qquad F=G,\qquad D=Y,\qquad L=O,\qquad B=B.
\]
In particular, the pairs of opposite face colours are $(W,Y)$, $(R,O)$, and $(G,B)$. This fixed reference frame is used throughout; centres do not move under the legal face turns.
The facelet numbering and a representative dual-sided partial observation are illustrated in Figure~\ref{fig:partial-observation}.
\begin{figure}[!htbp]
\centering
\includegraphics[width=0.70\textwidth]{figures/fig04.pdf}
\caption{Facelet numbering for a $3\times3\times3$ cube and a partial sticker observation. The two shaded faces are prescribed (18 facelets); the four grey faces are unobserved, while the six centre colours remain fixed. Facelet positions follow the $U,R,F,D,L,B$ convention defined above.}
\label{fig:partial-observation}
\end{figure}

\needspace{5\baselineskip}
\paragraph{Face-turn generators.}
We write $U,R,F,D,L,B$ for clockwise quarter-turns of the corresponding faces, viewed from outside the cube. The moves permute the 54 facelet positions and generate
\[
G:=\langle U,R,F,D,L,B\rangle\le S_{54}.
\]
For related permutation representations of the $3\times3\times3$ cube, see \href{https://github.com/cubing/cubing.js}{cubing.js} and the \href{https://alpha.twizzle.net/edit/?puzzle=3x3x3}{Twizzle editor}.

In our zero-based indexing, the generators are listed below in disjoint-cycle notation. A cycle $(a\,b\,c\,d)$ sends the sticker at $a$ to $b$, at $b$ to $c$, and so on; unlisted positions are fixed.
\begin{equation*}
\begin{aligned}
U&:=(0,\!2,\!8,\!6)(1,\!5,\!7,\!3)(9,\!18,\!36,\!45)(10,\!19,\!37,\!46)(11,\!20,\!38,\!47) \\
R&:=(2,\!51,\!29,\!20)(5,\!48,\!32,\!23)(8,\!45,\!35,\!26)(9,\!11,\!17,\!15)(10,\!14,\!16,\!12) \\
F&:=(6,\!9,\!29,\!44)(7,\!12,\!28,\!41)(8,\!15,\!27,\!38)(18,\!20,\!26,\!24)(19,\!23,\!25,\!21) \\
D&:=(15,\!51,\!42,\!24)(16,\!52,\!43,\!25)(17,\!53,\!44,\!26)(27,\!29,\!35,\!33)(28,\!32,\!34,\!30) \\
L&:=(0,\!18,\!27,\!53)(3,\!21,\!30,\!50)(6,\!24,\!33,\!47)(36,\!38,\!44,\!42)(37,\!41,\!43,\!39) \\
B&:=(0,\!42,\!35,\!11)(1,\!39,\!34,\!14)(2,\!36,\!33,\!17)(45,\!47,\!53,\!51)(46,\!50,\!52,\!48)
\end{aligned}
\end{equation*}
The cycles act on sticker positions, not on the six colour names. For any colouring $s$ and generator $g$, the resulting colouring is $(g\cdot s)(i):=s(g^{-1}(i))$. The action of $G$ on the solved colouring is faithful, and its orbit is precisely the set of reachable configurations with fixed centres.

A state is called \emph{reachable} if it belongs to $G\cdot s_0$. The classical orientation and permutation constraints imply that the number of such states is
\begin{equation}\label{eq:cube-group-order}
|G|=\frac{8!\,3^7\,12!\,2^{11}}{2}
=43\,252\,003\,274\,489\,856\,000\approx4.3\times10^{19}.
\end{equation}
The constraints leading to this formula are stated precisely in Proposition~\ref{prop:group-structure}. A partially observed colouring is represented in the implementation by a 54-character string in which $\mathrm{X}$ denotes an unobserved facelet. The group action, sticker order, and solved colour scheme above define the meaning of every such string.

\subsection{Piece notation and orientation conventions}

It is convenient to describe configurations through movable pieces rather than individual facelets. There are eight corner pieces, each carrying three facelets, and twelve edge pieces, each carrying two facelets; the six centres are fixed and carry one facelet each. We denote corners by the triple of faces they occupy in the solved state,
\[
\mathrm{URF},\ \mathrm{UFL},\ \mathrm{ULB},\ \mathrm{UBR},\ \mathrm{DFR},\ \mathrm{DLF},\ \mathrm{DBL},\ \mathrm{DRB},
\]
and edges by the pair of faces they occupy in the solved state,
\[
\mathrm{UR},\ \mathrm{UF},\ \mathrm{UL},\ \mathrm{UB},\ \mathrm{DR},\ \mathrm{DF},\ \mathrm{DL},\ \mathrm{DB},\ \mathrm{FR},\ \mathrm{FL},\ \mathrm{BL},\ \mathrm{BR}.
\]
A corner has three possible orientations in any corner slot. Using the standard corner-twist convention, its orientation belongs to \(\mathbb Z_3\); the reference value 0 places its \(U\)- or \(D\)-coloured sticker on a \(U\) or \(D\) face, while the values 1 and 2 distinguish the two cyclic twists. An edge has two possible orientations, indexed by \(\mathbb Z_2\) using the standard edge-flip convention. The conventions are fixed consistently with the facelet numbering and generators above so that legal moves preserve the orientation sums specified below \citep{kociemba1992,joyner1997}.

For complete reproducibility, the ordered facelet-index tuples for the corner and edge slots are
\[
\begin{aligned}
(\mathcal F^C_0,\ldots,\mathcal F^C_3)
&=((8,9,20),(6,18,38),(0,36,47),(2,45,11)),\\
(\mathcal F^C_4,\ldots,\mathcal F^C_7)
&=((29,26,15),(27,44,24),(33,53,42),(35,17,51)),\\[2pt]
(\mathcal F^E_0,\ldots,\mathcal F^E_5)
&=((5,10),(7,19),(3,37),(1,46),(32,16),(28,25)),\\
(\mathcal F^E_6,\ldots,\mathcal F^E_{11})
&=((30,43),(34,52),(23,12),(21,41),(50,39),(48,14)).
\end{aligned}
\]
Within each tuple, the facelets are ordered as the corresponding piece label is written. If $C_q=(C_{q,0},C_{q,1},C_{q,2})$ and $E_q=(E_{q,0},E_{q,1})$ are the solved colour tuples of corner piece $q$ and edge piece $q$, respectively, then placing piece $q$ in slot $p$ with orientation $r$ assigns $C_{q,(i+r)\bmod 3}$ to the $i$-th facelet of $\mathcal F^C_p$ and $E_{q,(i+r)\bmod 2}$ to the $i$-th facelet of $\mathcal F^E_p$. This explicitly defines the local colour maps $\chi_C$ and $\chi_E$ used in the admissibility tests.

With this notation a configuration is described by a corner permutation \(\sigma_c\in S_8\), a corner orientation vector \(\tau_c\in\mathbb{Z}_3^{8}\), an edge permutation \(\sigma_e\in S_{12}\), and an edge orientation vector \(\tau_e\in\mathbb{Z}_2^{12}\). The following classical characterization of reachability will be used throughout.

\begin{proposition}[Structure of the cube group; see \citep{joyner1997,kociemba1992}]
\label{prop:group-structure}
A tuple \((\sigma_c,\tau_c,\sigma_e,\tau_e)\) corresponds to a reachable configuration if and only if
\[
\sum_{i} \tau_c[i] \equiv 0 \pmod 3, \qquad
\sum_{j} \tau_e[j] \equiv 0 \pmod 2, \qquad
\operatorname{sgn}(\sigma_c) = \operatorname{sgn}(\sigma_e).
\]
Consequently, the orientation and permutation constraints yield the group order in Equation~\eqref{eq:cube-group-order}.
\end{proposition}

The corner-orientation and edge-orientation constraints apply independently to the two classes of cubies. The only condition \emph{coupling} a corner assignment to an edge assignment is the equality of their permutation parities. Indeed, each legal quarter-turn induces an odd permutation of four corner slots and an odd permutation of four edge slots; the signs therefore change together. Conversely, the three conditions in Proposition~\ref{prop:group-structure} characterize all reachable configurations. This separation explains the parity-matched product formula derived in Section~\ref{sec:oracle}.

\subsection{Partial observations}

An observation is specified by a set $D\subseteq\mathcal F$ of known facelet positions and a map $o:D\to C$ giving their colours. Equivalently, we may use the 54-character alphabet $C\cup\{\mathrm X\}$, with $\mathrm X$ at unobserved positions. We use $o$ for either equivalent description when no ambiguity arises. An observation is \emph{centre-consistent} if $o(c)=s_0(c)$ for every $c\in D\cap\mathcal F_{\mathrm{ctr}}$.

\begin{definition}[Compatible reachable configurations]
\label{def:compatible-set}
The set of reachable complete configurations and the compatible set for an arbitrary observation are, respectively,
\[
\mathcal S_{\mathrm{reach}}:=G\cdot s_0,\qquad
\mathcal C(o):=\{s\in\mathcal S_{\mathrm{reach}}:\ s(i)=o(i)\text{ for every }i\in D\}.
\]
The \emph{counting function} is defined by $N(o):=|\mathcal C(o)|$.
\end{definition}

Thus $\mathcal C(o)$ is a set of physical states; $N(o)$ is its cardinality, not an independent mathematical object. Both are defined even for an inconsistent observation, in which case $\mathcal C(o)=\varnothing$ and $N(o)=0$. In particular, a wrong centre colour makes the observation inconsistent. If no sticker is prescribed, $\mathcal C(o)=\mathcal S_{\mathrm{reach}}$ and $N(o)=|G|$. We use $N(o)$ in the algorithm and numerical tables because it is convenient to name the function computed by the oracle.

\subsection{The counting and enumeration problems}

We study two problems.

\begin{problem}[Exact counting]
Given a partial observation \((D,o)\), compute \(N(o)=|\mathcal{C}(o)|\).
\end{problem}

\begin{problem}[Exact enumeration]
Given a partial observation \((D,o)\), output every configuration in \(\mathcal{C}(o)\), for instance as 54-character strings.
\end{problem}

The first problem asks for the size of the hypothesis space consistent with what is seen; the second asks to list that space. A procedure that solves both is called an \emph{exact reachability oracle for partial observations}. The oracle is not a solver for a single fully specified state (that is the task of classical cube solvers \citep{kociemba1992}), nor a distance estimator (that is the task of pattern databases \citep{korf1997}); it answers a constrained counting and enumeration question.

The problems are well posed and admit immediate sanity checks, which we use as validation anchors in Section~\ref{sec:validation}.

\paragraph{Special cases.}
\begin{enumerate}
\item \emph{Empty observation} (\(D=\varnothing\)): \(\mathcal C(o)=\mathcal S_{\mathrm{reach}}\), hence
\[
N(o)=|\mathcal S_{\mathrm{reach}}|=|G|.
\]
\item \emph{Total observation} (\(D=\mathcal F\)): if \(o\) is reachable then \(\mathcal{C}(o)\) is a singleton and \(N(o)=1\); otherwise \(N(o)=0\).
\item \emph{Centre conflict}: if some observed centre disagrees with \(s_0\), then \(N(o)=0\).
\item \emph{Five solved faces.} For an observation consisting of five complete solved faces, each monochrome and matching its fixed centre colour, the remaining face is uniquely determined. Since all nine stickers of each of the five observed colours are already accounted for, the remaining face must consist entirely of the sixth colour. Thus, the only compatible reachable configuration is the solved cube, and \(N(o)=1\). This is the canonical five-face case reported in Table~\ref{tab:reference-values}.
\end{enumerate}

Cases 1--3 follow directly from Definition~\ref{def:compatible-set} and the
structure of the reachable state set. Case 4 follows directly from the fixed colour multiplicities and provides a strong, non-trivial check on any implementation. The formal guarantee
for arbitrary observations is established by Theorem~\ref{thm:exact-counting}.
The empirical validation in Section~\ref{sec:validation} focuses on analytic
boundary cases, independent reachability checks, and count--enumeration
consistency where full enumeration is practical. The application in
Section~\ref{sec:application} exercises a structured subfamily, namely two
\(3\times3\) blocks on a fixed pair of faces.

\subsection{Why an algorithmic oracle is needed}

When \(D=\varnothing\), the answer is the group order of
Proposition~\ref{prop:group-structure}, a closed product. When \(D=\mathcal F\), the
answer is \(0\) or \(1\). For an arbitrary partial observation, however,
\(\mathcal C(o)\) is a constraint-defined subset of the reachable state set
rather than a subgroup or a coset. The standard group-order decomposition does
not directly yield \(N(o)\) in closed form for arbitrary sticker-level
constraints. This is why the value \(N(o)\) must be computed from the
observation rather than read off a formula. Section~\ref{sec:oracle} shows that,
despite the absence of a direct closed-form expression, the structure of
Proposition~\ref{prop:group-structure} makes the computation tractable for the
\(3\times3\times3\) cube via dynamic programming over two fixed-size state
spaces.

\section{Exact Oracle}
\label{sec:oracle}

This section develops the exact counting-and-enumeration procedure implemented in \textit{CubeState}. For a centre-consistent partial observation \(D,o\), it computes
\[
N(o)=|\mathcal C(o)|
\]
by dynamic programming over two fixed-size state spaces and, when requested, enumerates configurations in \(\mathcal C(o)\) by lazy depth-first backtracking. The construction relies on the corner/edge factorization and the parity invariant stated in Proposition~\ref{prop:group-structure}. The counting mode does not enumerate the full state space. For mosaic design, the same count acts as a feasibility test for the two colour blocks assigned to a single cube.

\subsection{Admissible piece placements}

Fix the order of the eight corner slots and twelve edge slots given in Section~\ref{sec:problem}. Let $\mathcal F^C_p\subset\mathcal F$ be the three facelet positions belonging to corner slot $p$, and let $\mathcal F^E_p\subset\mathcal F$ be the two facelet positions belonging to edge slot $p$. Every non-centre facelet occurs in exactly one of these slot sets. For a corner piece label $q$, an orientation $r\in\mathbb Z_3$, and a slot $p$, write $\chi_C(p,q,r;i)$ for the colour at $i\in\mathcal F^C_p$ produced by that placement in the fixed reference scheme. Define $\chi_E(p,q,r;i)$ analogously for edge orientations $r\in\mathbb Z_2$.

A placement is admissible if and only if its colours match the observation at every facelet of that slot that has been revealed. Formally, define the slotwise allowed sets
\begin{align*}
A^C_p(o)&:=\{(q,r):q\in\{0,\ldots,7\},\ r\in\mathbb Z_3,\ 
\chi_C(p,q,r;i)=o(i)\ \forall i\in D\cap\mathcal F^C_p\},\\
A^E_p(o)&:=\{(q,r):q\in\{0,\ldots,11\},\ r\in\mathbb Z_2,\ 
\chi_E(p,q,r;i)=o(i)\ \forall i\in D\cap\mathcal F^E_p\}.
\end{align*}
The tests are local: the admissibility of a corner placement never depends on an edge placement, and vice versa. However, different slots must contain different physical pieces, each class must satisfy its orientation-sum invariant, and their completed permutations must have equal parity. These remaining constraints are handled by subset dynamic programming and one final parity match.

\subsection{Corner dynamic programming}

Process the eight corner slots in the fixed order $0,\ldots,7$. After filling the first $k$ slots, record only the set $M$ of already used corner pieces, the accumulated twist $t\in\mathbb Z_3$, and the inversion parity $p\in\mathbb Z_2$ of the sequence of selected piece labels. These variables are sufficient: the future admissible choices depend on $M$ and the next slot, and the two final reachability conditions depend on the accumulated twist and parity.

Let $\mathrm{dp}_C[M,t,p]$ count admissible assignments of the first $k=\operatorname{popcount}(M)$ corner slots having exactly these summary variables. Initialise $\mathrm{dp}_C[0,0,0]=1$, with every other entry zero. To extend an entry, choose $(q,r)\in A^C_k(o)$ with $q\notin M$. Define
\[
\iota(q,M):=\bigl|\{q'\in M:q'>q\}\bigr|\bmod 2,
\]
the parity of the new inversions created by appending $q$. The destination is
\[
M':=M\cup\{q\},\qquad t':=(t+r)\bmod 3,\qquad p':=p\oplus\iota(q,M),
\]
and the recurrence increments
\begin{equation}\label{eq:corner-recurrence}
\mathrm{dp}_C[M',t',p']\leftarrow\mathrm{dp}_C[M',t',p']+\mathrm{dp}_C[M,t,p].
\end{equation}
The arrow adds the count of each predecessor to the destination entry. An equivalent implementation can update parity by counting smaller unused labels at each placement. The two conventions differ on partial assignments but give the same parity for every completed permutation.

For a completed assignment, the appended piece labels form a permutation of all eight corners, so the accumulated inversion parity agrees with its sign. By the corner twist-sum invariant, only residue $t=0$ is permitted. Therefore, with $M_C:=2^8-1=255$, the even- and odd-parity corner counts are
\begin{equation}\label{eq:corner-final}
C_{\mathrm{even}}:=\mathrm{dp}_C[M_C,0,0],\qquad C_{\mathrm{odd}}:=\mathrm{dp}_C[M_C,0,1].
\end{equation}
The table contains $2^8\cdot3\cdot2=1{,}536$ possible summary states. The recurrence counts every admissible corner assignment once because its ordered list of piece--orientation choices defines a unique path through the masks.

\subsection{Edge dynamic programming}

The edge recurrence has the same logic, now with twelve slots and orientation residues in $\mathbb Z_2$. The entry $\mathrm{dp}_E[M,f,p]$ counts locally admissible assignments of the first $k=\operatorname{popcount}(M)$ edge slots, with used-piece mask $M$, total flip $f\in\mathbb Z_2$, and inversion parity $p\in\mathbb Z_2$. Initialise $\mathrm{dp}_E[0,0,0]=1$ and other entries at zero.

For $(q,r)\in A^E_k(o)$ with $q\notin M$, form
\[
M':=M\cup\{q\},\qquad f':=(f+r)\bmod 2,\qquad p':=(p+\iota(q,M))\bmod 2,
\]
where $\iota(q,M)$ is the same inversion-count formula, now applied to edge labels. Increment
\begin{equation}\label{eq:edge-recurrence}
\mathrm{dp}_E[M',f',p']\leftarrow\mathrm{dp}_E[M',f',p']+\mathrm{dp}_E[M,f,p].
\end{equation}
At the full mask $M_E:=2^{12}-1=4095$, admissible reachable edge assignments require flip residue zero. Define
\begin{equation}\label{eq:edge-final}
E_{\mathrm{even}}:=\mathrm{dp}_E[M_E,0,0],\qquad E_{\mathrm{odd}}:=\mathrm{dp}_E[M_E,0,1].
\end{equation}
The edge table has $2^{12}\cdot2\cdot2=16{,}384$ summary states. As on the corner side, every locally admissible ordered assignment is represented once, and its final inversion parity equals the parity of the completed edge permutation.

\subsection{Parity aggregation}

The orientation-sum constraints have already been imposed separately in Equations~\eqref{eq:corner-final} and~\eqref{eq:edge-final}. A corner assignment and an edge assignment can be combined into one reachable cube exactly when their permutation parities agree. Hence an admissible complete state belongs to exactly one of two disjoint classes: even corners with even edges, or odd corners with odd edges. For a centre-consistent observation this yields the exact formula
\begin{equation}\label{eq:count-formula}
\boxed{N(o)=C_{\mathrm{even}}E_{\mathrm{even}}+C_{\mathrm{odd}}E_{\mathrm{odd}}.}
\end{equation}
For an inconsistent centre observation, $N(o)=0$ before any dynamic programming is attempted. The two tables together contain only $1{,}536+16{,}384=17{,}920$ states, regardless of the potentially enormous value of $N(o)$.

\subsection{Correctness of the counting oracle}

\begin{lemma}[Locality of sticker constraints]
\label{lem:decomposition}
For a centre-consistent observation $o$, a complete corner--edge assignment matches every observed facelet if and only if all its slotwise placements belong to the allowed sets $A^C_p(o)$ and $A^E_p(o)$.
\end{lemma}
\begin{proof}
The non-centre facelets form a disjoint union of the eight corner-slot sets and twelve edge-slot sets. Each observed colour therefore constrains exactly one slot. Centre colours have already been checked. Thus matching all observed positions is equivalent to satisfying every local membership test.
\end{proof}

\begin{lemma}[Corner DP invariant]
\label{lem:corner-dp}
After processing any number $k$ of corner slots, $\mathrm{dp}_C[M,t,p]$ counts exactly the locally admissible assignments of the first $k$ slots whose piece set, twist residue, and inversion parity are $M,t,p$, respectively.
\end{lemma}
\begin{proof}
For $k=0$ the empty assignment has count one at $(0,0,0)$. Assume the statement holds after $k$ slots. Every extension chooses a unique unused piece $q$ and orientation $r$ allowed at slot $k$. Conversely, every admissible assignment of $k+1$ slots has exactly one predecessor obtained by deleting its last placement. The recurrence~\eqref{eq:corner-recurrence} adds the count of this predecessor to exactly the destination with the required mask, twist and inversion parity. Induction completes the proof.
\end{proof}

\begin{lemma}[Edge DP invariant]
\label{lem:edge-dp}
The analogous statement holds for $\mathrm{dp}_E[M,f,p]$, with flip residue modulo two and twelve edge slots.
\end{lemma}
\begin{proof}
The induction is identical to Lemma~\ref{lem:corner-dp}, using the edge transition~\eqref{eq:edge-recurrence} and the edge-allowed sets $A^E_p(o)$.
\end{proof}

\begin{proposition}[Unique representation of reachable states]
\label{prop:bijection}
The assignment of cubies and orientations satisfying the local observation conditions, both orientation-sum conditions and the common-parity condition is in bijection with $\mathcal C(o)$.
\end{proposition}
\begin{proof}
Every completed assignment specifies a unique colour at every facelet: two different piece--orientation assignments differ on at least one position. Its global invariants make it a reachable cube by Proposition~\ref{prop:group-structure}, and the local conditions make it compatible with $o$ by Lemma~\ref{lem:decomposition}. Conversely, a reachable colouring determines uniquely which physical corner and edge occupies each slot and with which orientation. The resulting placement lists meet the local conditions and all three invariants. The constructions are mutually inverse.
\end{proof}

\begin{theorem}[Exact counting]
\label{thm:exact-counting}
For every partial observation $o$, the algorithm returns the exact cardinality $N(o)=|\mathcal C(o)|$. For a centre-consistent observation it is given by Equation~\eqref{eq:count-formula}; otherwise it is zero.
\end{theorem}
\begin{proof}
For centre-consistent $o$, Lemmas~\ref{lem:corner-dp} and~\ref{lem:edge-dp} prove that the terminal entries in Equations~\eqref{eq:corner-final} and~\eqref{eq:edge-final} count all and only the locally admissible corner and edge assignments satisfying the required orientation residues, distinguished by permutation parity. By Proposition~\ref{prop:bijection} the pairs corresponding to reachable full states are exactly those of equal parity. The two parity classes are disjoint and contribute the two products in Equation~\eqref{eq:count-formula}. If a centre assignment is contradictory, $\mathcal C(o)=\varnothing$ by definition, so the returned count is zero.
\end{proof}

\subsection{Enumeration of compatible configurations}
\label{subsec:enumeration}

The counting recurrence computes a cardinality rather than explicit cube states. CubeState enumerates compatible configurations by depth-first backtracking over the admissible placements defined in Section~\ref{sec:problem}. The generator assigns distinct corner pieces, followed by distinct edge pieces, and checks the orientation sums and common permutation parity before emitting a completed state. The arrays $c_p,c_o,e_p,e_o$ record the selected corner pieces and orientations and the selected edge pieces and orientations, respectively. The function $\operatorname{parity}$ is the inversion count of a completed piece permutation modulo two.

{\small
\begin{verbatim}
EnumerateCompatibleStates(observation):
    if centre colours are inconsistent:
        return

    AC, AE <- admissible piece-orientation pairs for all slots
    cp, co <- arrays of length 8
    ep, eo <- arrays of length 12

    CornerDFS(k, usedC):
        if k = 8:
            if sum(co) mod 3 = 0:
                yield from EdgeDFS(0, empty set)
            return
        for (q, r) in AC[k]:
            if q not in usedC:
                cp[k], co[k] <- q, r
                add q to usedC
                yield from CornerDFS(k + 1, usedC)
                remove q from usedC

    EdgeDFS(k, usedE):
        if k = 12:
            if sum(eo) mod 2 = 0
               and parity(cp) = parity(ep):
                yield BuildFaceletState(cp, co, ep, eo)
            return
        for (q, r) in AE[k]:
            if q not in usedE:
                ep[k], eo[k] <- q, r
                add q to usedE
                yield from EdgeDFS(k + 1, usedE)
                remove q from usedE

    yield from CornerDFS(0, empty set)
\end{verbatim}
}

$\operatorname{BuildFaceletState}$ places the selected corner and edge stickers at the facelet positions defined in Section~\ref{sec:problem} and inserts the six fixed centre colours. Each completed assignment produces one 54-character colouring. The generator emits configurations one at a time without storing the complete set $\mathcal C(o)$.

Its running time depends on the number of partial assignments explored, including branches that do not lead to valid complete configurations. Consequently, no polynomial-delay or output-polynomial running-time bound is claimed for the backtracking procedure. For observations with many compatible states, full enumeration may be impractical simply because the output itself is enormous; for example, the empty observation has
\[
|\mathcal C(o)|=|G|
\]
compatible states. In such cases the counting mode is useful, while enumeration is normally stopped after the first state or after a required sample.

The enumeration procedure is consistent with the counting procedure by construction: both use the same admissibility predicates and the same global constraints of Proposition~\ref{prop:group-structure}. This consistency is used as a validation check in Section~\ref{sec:validation}.

\subsection{Computational characteristics}

\paragraph{Counting.}
For the fixed \(3\times3\times3\) cube, the two dynamic-programming tables have fixed size:
\[
1{,}536 \text{ corner states}, \qquad 16{,}384 \text{ edge states}.
\]
The worst case occurs for the empty observation, where every piece--orientation pair is admissible. In that case the number of table updates is bounded by
\[
\sum_{k=0}^{7}\binom{8}{k}\cdot 6\cdot 3(8-k)=18{,}432
\]
corner transitions and
\[
\sum_{k=0}^{11}\binom{12}{k}\cdot 4\cdot 2(12-k)=196{,}608
\]
edge transitions, i.e.\ about \(2.15\times10^{5}\) transitions in total. For constrained observations, admissibility filtering only reduces this number. Hence counting is a fixed-size dynamic-programming computation for the \(3\times3\times3\) cube, independent of the magnitude of \(N(o)\).

\paragraph{Enumeration.}
Listing all configurations in \(\mathcal C(o)\) is a different computational task. Any complete enumeration procedure requires at least \(\Omega(N(o))\) time to output all compatible configurations, since their number can be as large as \(|G|=43\,252\,003\,274\,489\,856\,000\). The depth-first backtracking generator described in Section~\ref{subsec:enumeration} may additionally explore partial assignments that cannot be extended to valid complete configurations. Therefore full enumeration is not expected to be practical for weakly constrained observations. In applications, enumeration is typically performed on demand: the system requests the first compatible state or a bounded sample, and stops once an assembly algorithm can be generated.

In counting mode, memory consumption is dominated by the two DP tables; enumeration additionally stores its current depth-first search path and the explicit assignment under construction. The final count may exceed the range of unsigned 64-bit integers, because
\[
|G| > 2^{64}-1.
\]
Thus exact arithmetic with 128-bit integers or arbitrary-precision integers is required for the final aggregation. The intermediate corner and edge counts themselves are much smaller, but the product can reach the full group order.

The number of counting-table states does not depend on how many completions exist; only the cost of enumerating all explicit completions grows at least linearly with their number.

\subsection{Worked example: a CDSI observation}
\label{subsec:cdsi-example}

Consider the CDSI-type observation of two adjacent working faces, $R$ and $F$. In the fixed $U,R,F,D,L,B$ facelet order, its pattern is
\[
\texttt{XXXXWXXXXOOROROORRBBGBGBBGGXXXXYXXXXXXXXOXXXXXXXXBXXXX}.
\]
An $\texttt{X}$ denotes an unspecified sticker. The six central colours agree with the fixed coordinate scheme. Because centre colours are already determined by $s_0$, explicitly supplying these six characters does not alter the compatible set. The allowed placement sets $A^C_p(o)$ and $A^E_p(o)$ for this observation lead to the following terminal DP counts.

Running the corner DP gives
\[
C_{\mathrm{even}}=228,
\qquad
C_{\mathrm{odd}}=228.
\]
Running the edge DP gives
\[
E_{\mathrm{even}}=349\,440,
\qquad
E_{\mathrm{odd}}=349\,440.
\]
Therefore the exact number of reachable configurations compatible with this partial observation is
\[
\begin{aligned}
N(o)
&=
C_{\mathrm{even}}E_{\mathrm{even}}
+
C_{\mathrm{odd}}E_{\mathrm{odd}}
\\
&=
228\cdot 349\,440
+
228\cdot 349\,440
\\
&=
159\,344\,640.
\end{aligned}
\]

\begin{figure}[t]
\centering
\includegraphics[width=0.92\textwidth]{figures/fig05.pdf}
\caption{Oracle output for the CDSI observation of Section~\ref{subsec:cdsi-example}: the 54-character pattern string, one compatible reachable configuration as a coloured unfolding, and the exact count $N(o)=159\,344\,640$. The assembly algorithm for this state is obtained by inverting a Kociemba-based solution.}

\label{fig:cubestate-output}
\end{figure}

Figure~\ref{fig:cubestate-output} shows the observation, one compatible full state, and the corresponding oracle output. Thus this seemingly simple dual-sided pattern admits exactly \(159\,344\,640\) physically reachable full cube configurations. The oracle can also generate the first such configuration and pass it to a standard cube solver to obtain an assembly algorithm.

This example illustrates the practical role of the oracle: it turns the question ``is this dual-sided block pair physically reachable?'' from an expert intuition problem into an exact computation. The many compatible hidden-face arrangements do not change the two visible blocks prescribed by the artwork.

\section{Validation and Reference Values}
\label{sec:validation}

Theorem~\ref{thm:exact-counting} proves correctness of the counting recurrence. The following tests check the \textit{CubeState} implementation on boundary cases, index conventions, independent solver verification, and count--enumeration consistency; the computed reference values provide regression targets.

\subsection{Boundary cases and computed reference observations}
\label{subsec:analytic}

Some boundary cases follow directly from the cube invariants; other partially observed configurations provide computed reference values.

\paragraph{Empty observation.} When no facelet is observed, the compatible set is the whole reachable state set, so the oracle must return
\[
N(o)=|\mathcal S_{\mathrm{reach}}|=|G|.
\]

\paragraph{Centre conflict.} If an observed centre facelet is assigned a colour different from the fixed scheme of Section~\ref{sec:problem}, no reachable configuration can agree with the observation, and the oracle must return \(N(o)=0\). This case checks that the centre-consistency precondition is enforced before any dynamic programming is performed.

\paragraph{Five solved faces.} For an observation consisting of five complete solved faces, each monochrome and matching its fixed centre colour, the sixth face is uniquely determined by the remaining colour. Consequently, the only compatible reachable state is the solved cube, and the oracle must return $N(o)=1$, as reported in Table~\ref{tab:reference-values}. This provides a non-trivial boundary check: the algorithm must correctly identify a unique reachable configuration from an almost complete observation.

\paragraph{Six observed faces, solved cube.} A total observation that coincides with the solved configuration must return \(N(o)=1\); a total observation that violates the group invariants must return \(N(o)=0\). Together with the five-face case, this checks the behaviour of the oracle at the deterministic end of the observation spectrum.

\paragraph{Computed one- to four-face references.} For one, two, three, or four solved faces, the oracle yields the counts in Table~\ref{tab:reference-values}. These are computed reference values rather than separately derived closed-form results. Cube symmetries preserving the relative geometry of the observed faces provide a further check: all opposite face pairs have the same count, as do all adjacent pairs. Together, the boundary cases and computed references cover widely varying sizes of compatible sets.

\subsection{Independent solver verification}
\label{subsec:independent}

The second level of validation is external. Every configuration emitted by the enumeration procedure in the validation runs is passed to an independent implementation of the two-phase Kociemba algorithm \citep{kociemba1992}. If the solver returns a sequence of moves leading from that configuration to the solved state, the configuration is certified reachable by an independently implemented Kociemba-based solver. Conversely, a failure of the solver on an enumerated state would indicate a defect in the mapping between the 54-character facelet string and the piece-level representation used internally by the DP. This check therefore provides an independent consistency check of the encoding conventions introduced in Section~\ref{sec:problem}.

It is important to stress the direction of this verification. The Kociemba solver does not count states and does not know about the partial observation; it only answers the question ``is this fully specified state reachable?'' The oracle supplies the candidate states, and the solver confirms them one by one. The solver is implemented separately from the counting and enumeration code, which is what makes the check meaningful.

\subsection{Count--enumeration consistency}
\label{subsec:consistency}

The third level of validation is internal but non-trivial. The counting procedure (dynamic programming over compressed states) and the enumeration procedure (backtracking search over explicit piece placements) share the same front-end that parses the observation into admissible piece--orientation pairs, but they use structurally different mechanisms: the former aggregates counts over masks, orientation residues, and parity, while the latter constructs full assignments one piece at a time. By construction, the number of states emitted by the enumerator must equal the value \(N(o)\) returned by the counter.

This equality is checked on boundary cases for which listing is practical and on additional experimentally generated observations with manageable compatible sets. In the mosaic workflow, many feasible observations have large \(N(o)\); there the system uses the oracle to count compatible states and obtains a first compatible state from the on-demand enumerator,
checking that this state agrees with the observation. Full count--enumeration equality is therefore not claimed for observations with astronomically large \(N(o)\).
A mismatch would indicate a bug in one of the two counting mechanisms while leaving the other untouched; agreement therefore corroborates the DP invariant of Lemmas~\ref{lem:corner-dp}--\ref{lem:edge-dp} and the parity aggregation of Theorem~\ref{thm:exact-counting}. The parsing layer, which is common to both procedures, is in turn controlled by the analytic cases and the independent solver check of Sections~\ref{subsec:analytic} and~\ref{subsec:independent}. Taken together, the three levels cover the parsing, the counting, and the enumeration components of the oracle.

\subsection{Reference values}

Table~\ref{tab:reference-values} collects the exact counts produced by the oracle for reference partial observations in which the observed faces are fully solved, i.e.\ monochrome. These values can serve as regression targets for independent implementations.

\begin{table}[ht]
\centering
\caption{Reachable configurations for solved-face observations.}
\label{tab:reference-values}
\small
\begin{tabular}{lr}
\toprule
Observed faces & \(N(o)\) \\
\midrule
None (empty observation) & \(43\,252\,003\,274\,489\,856\,000\) \\
One solved face (any of the six faces) & \(963\,158\,999\,040\) \\
Two opposite solved faces & \(31\,850\,496\) \\
Two adjacent solved faces & \(829\,440\) \\
Three solved faces without a common corner & \(576\) \\
Three solved faces with a common corner & \(96\) \\
Four solved faces forming two opposite pairs & \(8\) \\
Four solved faces with one opposite pair & \(2\) \\
Five solved faces & \(1\) \\
Six solved faces, i.e.\ the solved cube & \(1\) \\
\bottomrule
\end{tabular}
\par\vspace{4pt}\noindent\begin{minipage}{\linewidth}\footnotesize\emph{Note.} Observed faces are monochrome and have the correct fixed centre colours. In the second four-face case, the other two faces are adjacent.\end{minipage}
\end{table}

\Needspace{10\baselineskip}
A comment is in order regarding the ``two adjacent faces'' entry. The value \(829\,440\) in Table~\ref{tab:reference-values} corresponds to a pair of \emph{monochrome} adjacent faces, i.e.\ both observed faces are uniformly one colour each. The CDSI-type observation used as a running example in Section~\ref{sec:oracle} is also supported on a pair of adjacent faces, but it is \emph{two-coloured}: the observed stickers prescribe a non-trivial pattern rather than a solid colour. For that observation the oracle returns
\[
N(o)=159\,344\,640,
\]
which is larger than \(829\,440\). The difference is expected and is itself a useful sanity check. For this particular two-coloured observation, the observed sticker pattern admits more piece--orientation assignments than the monochrome reference observation, and consequently the compatible set is larger. This comparison is specific to the two observations shown here; it is not a universal statement about all non-monochrome face patterns.

The reference values of Table~\ref{tab:reference-values}, together with the worked CDSI example of Section~\ref{subsec:cdsi-example}, provide a compact set of numerical benchmarks for independent implementations. The worked example also reports the parity-separated intermediate counts, enabling a more detailed check of the dynamic-programming construction.

\section{Application: Multi-Sided Rubik's Cube Mosaics}
\label{sec:application}

The exact oracle developed in Sections~\ref{sec:problem}--\ref{sec:validation} underpins the dual-sided mosaic synthesis workflow. For each paired set of image blocks, \textit{CubeState} computes the exact number \(N(o)\) of physically reachable full configurations. A positive count establishes that the blocks can coexist on the selected faces, and the program constructs a compatible full cube state. If the count is zero, \textit{dsCubeMosaic} applies oracle-verified changes to the block pair and repeats the feasibility test. For a valid standard-colour input and working-face assignment, the final fallback begins with a reachable pattern and retains only verified modifications, yielding an adapted pair that can be assembled. The system generates corresponding face-turn instructions for both adjacent and opposite working faces. The adapted result is not necessarily the closest possible reproduction of the input images.

\subsection{Reference implementation and operating modes}

The Python-based \textit{dsCubeMosaic} system supports four operating modes: single-cube analysis and full-mosaic synthesis for adjacent working faces, as well as single-cube analysis and full-mosaic synthesis for opposite working faces.

In mosaic modes, the user supplies two raster images whose dimensions are divisible by three. The program prepares raster inputs in the six-colour cube palette, preserving pre-quantised pixel art or optionally applying resizing and Floyd--Steinberg dithering to photographic images; the image conversion stage is separate from the exact reachability oracle. For the experiments reported below, both layouts were already prepared as $30\times30$ pixel images in the six-colour palette before being supplied to the system. Each layout is partitioned into \(3\times3\) blocks. The \(i\)-th block of the first image and the \(i\)-th block of the second image form the partial observation for the \(i\)-th cube. The system then checks reachability via the oracle, repairs infeasible observations if necessary (Section~\ref{subsec:cascade}), generates a first compatible full state, and obtains an assembly algorithm by inverting a Kociemba-based solution \citep{kociemba1992}, where the move sequence is expressed in standard face-turn notation \citep{singmaster1981}.

Two centre-assignment strategies are supported. In \emph{fixed-centre} mode, one ordered pair of working faces is assigned throughout the mosaic. In \emph{free-centre} mode, each cube selects a geometrically admissible pair (adjacent or opposite, as required). The effect of this choice on recolouring depends on the input images; the four test runs below exhibited fewer modifications in free-centre mode.

Adapted mosaics and per-cube assembly algorithms are exported as image files and text listings. The detailed software architecture, export formats, and user interface are not the subject of this paper.

\subsection{Heuristic repair cascade}
\label{subsec:cascade}

For a selected pair of working faces, the system first assembles the partial observation and evaluates \(N(o)\). A compatible observation can be passed directly to state generation. When \(N(o)=0\), the program attempts to modify the visible colour blocks, checking each proposed result with the exact oracle. The repair logic consists of the strategies shown in Table~\ref{tab:cascade}. It is a practical search procedure and is not claimed to minimise the number of modified stickers or a perceptual distance.

\begin{table}[ht]
\centering
\caption{Oracle-verified repair strategies in \textit{dsCubeMosaic}.}
\label{tab:cascade}
\footnotesize
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{2.35cm} >{\raggedright\arraybackslash}X >{\raggedright\arraybackslash}X@{}}
\toprule
Strategy & Mechanism (summary) & Use in the workflow \\
\midrule
Direct feasibility & Count reachable full configurations for the original paired blocks. & No recolouring when \(N(o)>0\). \\
Global recolouring & Repair excess occurrences of a colour using constrained substitutions. & Attempted early for adjacent faces and later for opposite faces. \\
Greedy local repair & Propose individual sticker replacements using penalties for colour excess and local inconsistencies. & Applied after the initial check and any early global attempt. \\
Bounded search & Explore small sets of sticker changes, using a restricted or extended substitution alphabet. & Search depth and order depend on the Fast/Deep profile and topology. \\
Extended repair & Try deeper combinations and recolouring of nearly monochrome faces. & Invoked when earlier stages fail; costly exploration is reduced in Fast mode. \\
Reachable-seed fallback & Start from a known reachable dual-sided pattern and restore original stickers singly or in pairs only when verified feasible. & Final feasibility-preserving adaptation when preceding attempts fail. \\
\bottomrule
\end{tabularx}
\par\vspace{4pt}\noindent\begin{minipage}{\linewidth}\footnotesize\emph{Note.} Search order and depth depend on the working-face topology and the selected Fast or Deep profile.\end{minipage}
\end{table}

The system uses distinct search policies for adjacent and opposite working faces. Adjacent-face processing starts with a global recolouring attempt, while opposite-face processing gives local and bounded searches priority. The Fast profile omits the costly deep enumeration attempted by the Deep profile. The single-cube interface also has a special case for pairs of monochrome blocks; this is not a universal initial stage of the full-mosaic repair loop.

The last strategy begins with a fully reachable assignment of the two working faces and accepts subsequent sticker restorations only after an exact feasibility check. Thus, for a valid standard-colour pair and a valid geometric working-face assignment, the repair procedure has a reachable adapted result even when the original pair cannot be constructed. This is a guarantee of \emph{feasibility}, not of preserving the initial image exactly or finding an optimal recolouring. The experiments in Section~\ref{subsec:experiments-setup} use the Deep search profile, single-candidate selection, and the no-priority colour-preservation setting. Alternative search profiles and candidate-selection policies are not evaluated.

\subsection{Experimental setup}\label{subsec:experiments-setup}

We evaluated the system on four mosaic configurations, covering the Cartesian product of two topologies (adjacent, opposite) and two centre modes (fixed, free). The experiments were run on a Windows 11 Pro system equipped with an AMD Ryzen 5 4500U six-core processor. The software was executed using Python 3.12. The inputs were two pre-quantized \(30\times30\) single-face pixel layouts in the six standard cube colours, prepared before these runs:

\begin{itemize}
\item \emph{Mona Lisa with a moustache}, an homage to Leonardo da Vinci, Invader, and Marcel Duchamp, from the author's \emph{RUBICON} exhibition catalogue \citep{maslov2024rubicon};
\item an original homage to Roy Lichtenstein's \emph{Spray} (1962), also from the author's \emph{RUBICON} exhibition catalogue \citep{maslov2024rubicon}.
\end{itemize}

\begin{figure}[!htbp]
\centering
\includegraphics[width=0.72\textwidth]{figures/fig06.pdf}
\caption{Pre-quantized $30\times30$ single-face input layouts used in all four mosaic experiments. Both layouts are the author's homages from the \emph{RUBICON} exhibition catalogue \citep{maslov2024rubicon}; both use the six standard Rubik's Cube colours. The image-to-pixel-layout conversion is not evaluated here.}
\label{fig:inputs}
\end{figure}
Each image corresponds to a \(10\times10\) grid of \(3\times3\) blocks, i.e.\ 100 cubes per mosaic. Pairing the images yields 100 dual-sided observations per configuration and 400 observations in total. Both source layouts are the author's own artworks. All four configurations use the Deep search profile, single-candidate selection, and no image-side priority. The pre-quantised images are processed without additional dithering.

For each cube, the system proceeded as follows: construct the 54-character partial observation; query the oracle; if \(N(o)=0\), invoke the repair cascade; extract the first compatible full state; generate an assembly algorithm via Kociemba's two-phase solver \citep{kociemba1992}; record the result.

\subsection{Results}

\begin{table}[htbp]
\centering
\caption{Recolouring, assembly verification, and generation times for four dual-sided mosaic configurations.}
\label{tab:experiments}
\footnotesize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}llrrrrrr@{}}
\toprule
Topology & Centres & \shortstack{Modified\\blocks} & \shortstack{Modified\\facelets} & \shortstack{Facelet\\change rate} & \shortstack{States\\verified} & \shortstack{Wall\\(s)} & \shortstack{CPU\\(s)} \\
\midrule
Adjacent & Free  & 75/200  & 130/1800 & 7.22\%  & 100/100 & 38.58 & 37.58 \\
Adjacent & Fixed & 170/200 & 270/1800 & 15.00\% & 100/100 & 9.03 & 8.17 \\
Opposite & Free  & 126/200 & 209/1800 & 11.61\% & 100/100 & 34.46 & 34.00 \\
Opposite & Fixed & 181/200 & 277/1800 & 15.39\% & 100/100 & 45.86 & 44.16 \\
\midrule
Total & & 552/800 & 886/7200 & 12.31\% & 400/400 & 127.93 & 123.91 \\
\bottomrule
\end{tabular}
\par\vspace{4pt}\noindent\begin{minipage}{\linewidth}\footnotesize\emph{Note.} Each configuration has 100 cubes, 200 observed blocks, and 1,800 visible facelets. Wall and CPU times are in seconds for the automated processing loop, including feasibility tests, repairs, and assembly-move generation; interactive input, final visualisation, and file saving are excluded. The total sums four separate runs. Timing values are rounded to two decimals.\end{minipage}
\end{table}

Table~\ref{tab:experiments} reports both the number of affected blocks and the number of individual visible facelets whose colours changed. We compared each source \(30\times30\) colour grid with the adapted grid at the same pixel positions, treating any changed symbol as one modified facelet; a \(3\times3\) block is modified if at least one of its nine symbols differs. The four configurations use the \emph{same pair} of source images under different constraint settings, rather than four independent image pairs. Across the four runs, 552 of 800 visible blocks and 886 of 7,200 facelets were modified. Among the 552 modified blocks, 465 (84.2\%) differed from the source in only one or two facelets, as verified by comparing the source colour layouts with the generated images. These counts measure the amount of recolouring, not perceived visual similarity.

The system successfully processes all 400 cube positions. The outputs contain 400 full 54-facelet configurations and 400 assembly instructions, including one zero-move case. We independently replayed every instruction from the solved cube using the face-turn permutations of Section~3.1 and compared the resulting states with the four exported JSON files. All 400 states matched exactly (399 non-empty move sequences and one zero-move case). The exported first- and second-face images reproduce the recolouring totals in Table~\ref{tab:experiments}; the face-block counts account for the cube-face orientation and the mirrored ordering on the second side of opposite-face mosaics.

The fraction of altered facelets varies with topology and centre mode. In both topologies, free-centre assignment required fewer facelet changes than fixed-centre assignment, in this single tested pair of images. These observations describe the experimental outputs; they are not a claim that the heuristic cascade minimises recolouring.

Figures~\ref{fig:inputs}--\ref{fig:physical} illustrate the results. Figure~\ref{fig:inputs} shows the two prepared input layouts. Figure~\ref{fig:adapted} displays the adapted adjacent-face and opposite-face mosaics. Figure~\ref{fig:physical} shows a physically assembled 100-cube adjacent-face mosaic generated by \textit{dsCubeMosaic} in fixed-centre mode using the default Deep search profile, confirming that the computed observations are not merely formally reachable but physically constructible. Together, the digital mosaics and the physical assembly illustrate the passage from image blocks to reachable cube states.

\begin{figure}[!htbp]
\centering
\includegraphics[width=0.62\textwidth]{figures/fig07.pdf}
\caption{Adapted mosaics from the four experimental runs in Table~\ref{tab:experiments}. The first two columns show the adapted Mona Lisa with a moustache and Spray layouts; the third displays their combined dual-sided arrangement. Rows correspond to adjacent/free, adjacent/fixed, opposite/free, and opposite/fixed modes. All panels were composed from the program's exported PNG files.}
\label{fig:adapted}
\end{figure}

\subsection{Qualitative observations}

The processing logs record the repair strategy that completed each cube. The program classifies an observation as already compatible only after the image blocks have been assigned to the selected physical faces, their in-plane orientations have been applied, and their centre stickers have been aligned with the fixed colours of those faces. Under this convention, 43 of 100 observations in each adjacent-face mode and 38 of 100 observations in each opposite-face mode were already reachable without further non-centre sticker changes. In each adjacent-face mode, global recolouring resolved 5 of the remaining observations, greedy repair 43, extended search 5, and the reachable-seed fallback 4. In each opposite-face mode, greedy repair resolved the remaining 62 observations. The V2 visual-refinement post-pass was applied only to adjacent-face runs: it refined 7 cubes in free-centre mode and 5 in fixed-centre mode. It was not applied to opposite-face runs. These figures describe the four reported runs rather than general frequencies for arbitrary input images.

\paragraph{Topology-dependent repair character.} Adjacent faces share movable pieces, so infeasibility can arise from a local contradiction, such as a corner requiring an impossible colour triple (e.g., white--yellow--red under the standard scheme). A targeted sticker edit may resolve such a conflict. Opposite faces do not share facelets, and no single movable piece carries stickers on both opposite faces. Their observations are nevertheless coupled through the common pool of corner and edge pieces and through the global orientation-sum and permutation-parity invariants.

\paragraph{Runtime.} The wall-clock processing times for the four 100-cube configurations were 38.58~s (adjacent/free), 9.03~s (adjacent/fixed), 34.46~s (opposite/free), and 45.86~s (opposite/fixed); Table~\ref{tab:experiments} also reports the corresponding CPU times. Measurements cover the automated cube-processing loop, including compatibility checks, heuristic repairs, Kociemba-based assembly-move generation, and diagnostic output. Interactive input, final visualisation, and file saving are excluded. Image preprocessing was measured separately and took 0.006--0.011~s per configuration.

\paragraph{Visual changes.} Of the 886 changed facelets, 367 were substitutions within the three opposite-colour pairs, as determined from the generated images; the remaining 519 changes used other substitutions. These counts describe pixel-level adaptation, not perceived image quality. In this experiment, free-centre modes preserved more original colour symbols than fixed-centre modes.

\begin{figure}[H]
\centering
\includegraphics[width=0.95\textwidth]{figures/fig08.pdf}
\caption{Physical assembly of a 100-cube adjacent-face mosaic generated by \textit{dsCubeMosaic} in fixed-centre mode using the default Deep search profile. This confirms that the computed observations are not merely formally reachable but physically constructible.}
\label{fig:physical}
\end{figure}

\subsection{Four-sided (belt) mosaics}
\label{subsec:four-sided}

The four-sided solver \textit{fsCubeMosaic}, integrated into \textit{MultiSidedCubeMosaic}, extends the workflow to four-sided (belt) layouts. Four independent \(3\times3\) image blocks are assigned to the four lateral faces in each cube's selected local orientation; the remaining two faces are unobserved. In the reference face mapping \(F,R,B,L\), images 1 and 3 occupy opposite faces, as do images 2 and 4. The block order of the opposite images 3 and 4 is mirrored relative to images 1 and 2.

In free-orientation mode, each cube may use its own proper spatial orientation from the 24 possible rotations. The solver first ranks all 24 orientations using centre compatibility, exact reachability counts, and an admissible local lower bound on adaptation cost. The final saved \(10\times10\) result records one exact-DP candidate per cube. Conditional on that selected orientation, the DP finds a reachable completion that minimises the number of changed non-centre stickers, using squared RGB distance in the six-colour palette as a tie-breaker. Each resulting full cube state is checked against the exact reachability model. Thus, the completion is minimum-cost for the selected orientation, but this experiment does not establish a global optimum over all 24 rotations.

\Needspace{5\baselineskip}
The saved example uses four source images (Mona Lisa, Spray, Dance, and Red Queen), each prepared as a \(30\times30\) six-colour layout and arranged on a \(10\times10\) grid of 100 physical cubes. Each cube position combines one corresponding \(3\times3\) block from each image, giving 36 visible stickers per cube. All 100 selected cube states were verified as reachable, and 100 assembly algorithms were generated. We independently replayed all 100 algorithms from the solved cube using the face-turn permutations of Section~3.1; every replay matched its corresponding saved 54-facelet state exactly. Of the 3,600 visible stickers, 823 were changed during adaptation (22.86\%): 672 non-centre changes and 151 mandatory centre corrections. All 100 cubes required at least one non-centre sticker change after orientation selection and centre correction, and 344 of the 400 image blocks contained at least one changed sticker. The mean and median numbers of changed stickers per cube were 8.23 and 8, respectively. These counts describe palette changes, not perceived image quality.

The recorded generation time was 16.235~s. This interval covers four-image preparation, orientation selection, adaptation, solving, and assembly-guide PDF creation; image preprocessing accounted for 0.028~s. Exact dynamic-programming completion took 13.162~s in total across the 100 cubes. These measurements characterise this run and are not a directly controlled timing comparison with the dual-sided experiments, whose timing scope differs.

Figure~\ref{fig:four-sided} compares the four source layouts with their adapted outputs. The four image surfaces form a wrap-around belt and are presented by changing the viewing direction; they are not all simultaneously visible from a single fixed viewpoint.

\begin{figure}[!htbp]
\centering
\includegraphics[width=\textwidth]{figures/fig09_four_sided.png}
\caption{Four source layouts (top row) and their corresponding adapted layouts (bottom row) for the \(10\times10\) four-sided (belt) mosaic. Each source is a \(30\times30\) six-colour image. Images 1 and 3, and images 2 and 4, occupy opposite faces; the block order of images 3 and 4 is mirrored.}
\label{fig:four-sided}
\end{figure}

The same partial-observation formulation can, in principle, be applied to three, five, or all six prescribed faces. We do not treat these as separate artistic classes in this paper. In the present mosaic setting, they do not offer a sufficiently coherent artistic composition or a practical visual-presentation format comparable to a dual-sided pair or a four-sided belt. This restriction is presentational rather than mathematical: the underlying observation model still permits arbitrary subsets of facelets.

\subsection{Discussion}

Exact completion counts distinguish feasible block pairs from incompatible ones. In the dual-sided application, when a pair cannot be realised, \textit{dsCubeMosaic} uses the oracle to test heuristic modifications, then generates a full reachable state and assembly instructions. The repair procedure establishes feasibility but does not optimise visual fidelity.

The four-sided example demonstrates that the same physical reachability constraints can be incorporated into a cost-based dynamic program for four prescribed faces. The reported result confirms that all 100 adapted cube states are reachable and that the 100 assembly instructions reproduce their saved states when replayed from the solved cube. The example remains a single demonstration, and the orientation search is bounded as described above.

In both mosaic classes, the adaptation cost is a combinatorial or palette-based measure rather than a perceptual image-quality metric. The results establish physical constructibility under the cube's reachability constraints; perceptual optimisation remains a separate task.

\section{Limitations and Future Work}
\label{sec:limitations}

The exact counting result applies to the standard \(3\times3\times3\) Rubik's Cube. The following limitations concern extensions of the oracle and the multi-sided mosaic applications.

\paragraph{Fixed puzzle size.} The construction exploits the concrete piece inventory of the \(3\times3\times3\) cube: eight corners with three orientations each and twelve edges with two orientations each. The DP tables grow as \(2^{n_c}\cdot 3\cdot 2\) and \(2^{n_e}\cdot 2\cdot 2\), where \(n_c\) and \(n_e\) are the numbers of corner and edge pieces. For the \(3\times3\times3\) cube these tables have \(1{,}536\) and \(16{,}384\) states. For larger puzzles the same idea applies in principle, but the subset masks become exponentially large: a \(4\times4\times4\) cube introduces additional piece types and, more importantly, the clean corner/edge factorization no longer holds because interior edges and wings break the independence of piece placements. Extending the oracle to larger cubes therefore requires a different decomposition, and exact counting may become intractable even where the group structure is known. We regard the \(3\times3\times3\) case as the natural domain of the present result, and the transfer to larger puzzles as a separate problem.

\Needspace{10\baselineskip}
\paragraph{Dual-sided heuristic repair and perceptual quality.} The dual-sided mosaic application (Section~\ref{sec:application}) uses a repair cascade designed for feasibility and practical speed rather than minimum visual distortion. The reachable-seed fallback in Table~\ref{tab:cascade} ensures a feasible adapted observation, but it does not minimise changes to the original image pair. In particular, the dual-sided repair procedure defines no perceptual distance function: the notion of ``visually close'' colours is implemented through a fixed substitution alphabet, not an optimised objective. The four-sided implementation uses exact dynamic programming to minimise non-centre sticker changes, with squared RGB palette distance as a tie-breaker, for a selected orientation. In the reported 100-cube run, all 24 orientations were ranked, but exact DP evaluated only one candidate per cube. The minimum-cost guarantee is therefore conditional on the selected orientation; it is not a proof of a global optimum over all 24 rotations. The cost itself is not a perceptual image-quality metric. Finding a perceptually nearest reachable observation under a specified visual-distance metric---for example, by A*, integer programming, or constraint programming---remains a separate problem. Likewise, the reported mosaic experiments measure adaptation of already prepared six-colour layouts, not the quality of converting photographs or paintings into single-face pixel mosaics.

\Needspace{6\baselineskip}
\paragraph{Empirical application scope.}
The experimental application includes four dual-sided configurations and one
four-sided \(10\times10\) example. These demonstrate the use of the partial-
observation framework for two and four prescribed faces, but do not constitute
a systematic evaluation across image classes, grid sizes, or all possible
observation patterns. The oracle itself accepts arbitrary partial observations,
and its correctness on such inputs is established by Theorem~\ref{thm:exact-counting}.
Empirically, we check analytic boundary cases, independent reachability of
generated states, and count--enumeration consistency where full enumeration is
practical. Broader experimental coverage remains future work.

\paragraph{Active identification.} For a partial observation with \(N(o)>0\), the oracle gives the number of compatible full states. If these states have a uniform prior, their entropy is \(H=\log_2 N(o)\). Revealing an unobserved sticker partitions this set by colour; applying the oracle to each possible outcome yields the sizes of these subsets and the expected posterior entropy under that prior. With a non-uniform prior, counts alone do not determine posterior probabilities. Selecting informative stickers sequentially is a possible extension \citep{spaan2012,gao2025cubebench}; it is not evaluated here.

\paragraph{Reproducibility.} The admissibility predicates, counting recurrences, and parity aggregation are specified in Sections~4.1--4.4, and the enumeration procedure in Section~\ref{subsec:enumeration}. Table~\ref{tab:reference-values} and the intermediate parity counts in Section~\ref{subsec:cdsi-example} provide numerical checks for independent implementations. The dual-sided and four-sided assembly sequences were replayed from the solved cube using the face-turn permutations of Section~3.1: all 400 dual-sided and all 100 four-sided sequences reproduced their corresponding saved 54-facelet states exactly.

\section{Conclusion}
\label{sec:conclusion}

Algorithm \textit{CubeState} combines corner--edge decomposition, subset dynamic programming, and parity aggregation to count exactly the reachable Rubik's Cube states compatible with arbitrary partial facelet observations. Its enumerator constructs compatible states on demand. The correctness proof, analytic checks, and computed reference values support independent verification and provide a foundation for further applications.

Applied in \textit{dsCubeMosaic}, the oracle verifies paired colour blocks on adjacent or opposite faces, while heuristic adaptation makes incompatible pairs constructible. The \textit{MultiSidedCubeMosaic} extension adds four-sided belt mosaics with four image blocks per cube; in one \(10\times10\) example, all 100 selected states were verified as reachable and all 100 assembly algorithms were independently replayed against the saved states. Together, the dual-sided and four-sided applications show how exact reachability constraints support physically realisable multi-sided mosaics.

\section*{Declaration of generative AI use}
OpenAI ChatGPT (GPT-6) was used to assist with English-language editing, manuscript formatting, and bibliographic organization. It was also used to assist in debugging algorithms, reviewing experimental logs, and checking cube-state records and computational results. The mathematical formulation, algorithm design, artwork, and experiments are the author's work. No figures or synthetic experimental data were generated by AI.

\printbibliography
\end{document}